\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,hmargin=1in,vmargin=0.93in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,60,106}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,
  pdftitle={Ordinary reductions in arbitrary dimension.},
  pdfauthor={Christopher D. Hacon},
  pdfsubject={Arithmetic geometry},
  pdfkeywords={Ordinary reduction, Frobenius, Hodge polygons, log canonical singularities, test ideals, Calabi-Yau varieties}]{hyperref}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\OO}{\mathcal O}
\newcommand{\Ql}{\mathbb Q_\ell}
\newcommand{\Qb}{\overline{\mathbb Q}_\ell}
\newcommand{\Cl}{\mathbb C_\ell}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\cris}{\mathrm{cris}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\ssm}{\mathrm{ss}}
\newcommand{\Fr}{\mathrm{Fr}}
\newcommand{\GR}{\Gamma_{\mathbb R}}
\newcommand{\GC}{\Gamma_{\mathbb C}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dens}{\overline{\delta}_K}
\newcommand{\code}[1]{{\small\texttt{#1}}}
\newcommand{\extp}[1]{\bigwedge\nolimits^{#1}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{corollary}[theorem]{Corollary}
\title[Ordinary reductions in arbitrary dimension]{Ordinary reductions in arbitrary dimension\\
 }
\author{Christopher D. Hacon}
\address{Department of Mathematics, University of Utah, Salt Lake City, UT 84112, USA}
\email{hacon@math.utah.edu}
\date{}

\begin{document}
\begin{abstract}
For a finite collection of smooth projective varieties over a number field,
we construct a single $\ell$-adic representation whose Frobenius trace
detects simultaneous ordinary reduction at almost every finite place.
The construction uses one exterior power for each interior vertex of each
Hodge polygon. Assuming a trace integrality statement and two assertions
about completed $L$-functions, we prove that the degree-one places of
simultaneous ordinary reduction have positive upper natural density.
For abelian varieties the trace integrality statement alone suffices.
Under all three hypotheses we deduce the weak ordinarity conjecture
of Musta\c{t}\u{a} and Srinivas. We apply it to log canonical and
Du Bois singularities, the comparison of multiplier ideals with test
ideals, and Frobenius splitting of log Calabi--Yau pairs.
\end{abstract}
\maketitle

\section{Ordinary reduction and the abelian case}\label{sec:intro}
Let $X$ be a smooth projective variety over a number field $K$.
For a finite place $v$ of good reduction, let $X_v$ denote
the reduction of $X$ at $v$. Write $k_v$ for the residue field, $p$ for its characteristic and $q_v=\#k_v$. The following conjecture generalizes a conjecture of Serre
for abelian varieties.

\begin{conjecture}[Ordinary reduction]
There are infinitely many finite places $v$ of $K$ at which
$X$ has good ordinary reduction.
\end{conjecture}

More precisely, one expects the set of such places to have
positive density. Under the arithmetic hypotheses stated below,
we prove that this set has positive upper natural density.
Moreover, our result holds simultaneously for any finite
collection of smooth projective varieties over $K$.

For an elliptic curve, ordinarity is equivalent to the trace
of Frobenius being prime to $p$. In higher dimensions, one
must compare the Newton and Hodge polygons in every
cohomological degree. Our main observation is that all these
comparisons can be encoded in a single Frobenius trace.

We use ordinarity in the sense of Bloch--Kato
\cite[Definition~7.2]{BK}. For a smooth proper variety $Y$ over a perfect
field of characteristic $p>0$, let $F$ denote absolute Frobenius and put
\[
 B_Y^a=\operatorname{im}\bigl(F_*\Omega_Y^{a-1}
             \xrightarrow{\,d\,}F_*\Omega_Y^a\bigr).
\]
Then $Y$ is \emph{ordinary} if $H^j(Y,B_Y^a)=0$ for every $a\ge1$ and
$j\ge0$. For an abelian variety this means that its $p$-rank equals its
dimension \cite[Example~7.4]{BK}.

For a set $S$ of finite places of $K$ write
\[
 \dens(S)=\limsup_{x\to\infty}
 \frac{\#\{v\in S\mid q_v\le x\}}{\#\{v\mid q_v\le x\}} .
\]
The places of residue degree one, those with $q_v=p$, have natural density
one by the prime ideal theorem. Throughout, \emph{almost all} means outside
a finite set.

\begin{theorem}\label{th:main}
Let $X_1,\ldots,X_m$ be smooth projective varieties over $K$. Let $S$ be
the set of degree-one places of good reduction for all $X_j$ at which
every $X_{j,v}$ is ordinary.
\begin{enumerate}
\item If all $X_j$ are abelian varieties, then Hypothesis~A implies $\dens(S)>0$.
\item In general, Hypotheses~A, B and C imply $\dens(S)>0$.
\end{enumerate}
\end{theorem}

Part~(1) gives the infinitude assertion in Serre's conjecture
\cite[\S1]{J}. For abelian surfaces, Sawin \cite[Theorems~2.1 and~2.3]{Sa}
computes the density unconditionally, using a twisted exterior square.
In arbitrary dimension Joshi \cite[Theorem~4.6]{J} obtains a conditional
result by studying Hodge--Witt reduction of the self-product.
As he observes in \cite[Remark~4.5]{J}, divisibility of a trace by $p$
need not imply divisibility of the individual eigenvalues. We use A to
pass from one to the other, choosing the exterior power according to the largest
$p$-rank occurring on a set of positive upper density.

Part~(2) treats all degrees simultaneously in the ordinarity conjecture
formulated by Suh \cite[Conjecture~1.1]{Su}. The argument leaves open the existence of
a natural density. The arithmetic hypotheses are stated below in classical
terms. Appendix~\ref{app:inputs} discusses their proposed sources in
\code{constantterm/gln}.

The representation $V$ constructed in Proposition~\ref{prop:vertices}
has smallest Hodge--Tate index zero. At almost every degree-one place,
\[
 v\in S\quad\Longleftrightarrow\quad
        \tr(\Fr_v\mid V)\in\Z\setminus p\Z .
\]
If $\dens(S)=0$, the twist $V(1)$ has integral trace on a set of density
one, yet has index $-1$. To exclude this possibility we compare the
orders of two products of reciprocal gamma factors at $0$ and $-1$.

Section~\ref{sec:weak} deduces weak ordinarity.
In Section~\ref{sec:applications} we use this to relate log canonicity
to dense $F$-pure type and Du Bois singularities to dense $F$-injective
type. We also compare multiplier and test ideals for all exponents
on the same reductions and study global Frobenius splitting for
Calabi--Yau varieties. Over a number field the positive upper density
in Theorem~\ref{th:main} persists in these applications.

\subsection*{Frobenius conventions}
Fix a rational prime $\ell$ and put $G_K=\operatorname{Gal}(\overline K/K)$.
Representations are continuous, finite dimensional and unramified outside
finitely many places. We write $\Fr_v$ for geometric Frobenius.
The cyclotomic character $\chi_\ell$ takes the value $q_v^{-1}$ on
$\Fr_v$ for $v\nmid\ell$, and $M(j)=M\otimes\chi_\ell^j$.

\subsection*{A. Trace integrality}
For any number field $K$, let $U$ be a $\Qb$-representation of $G_K$. Suppose that for some
$C_0>0$ and $\theta\in\mathbb R$, on a set of unramified places of
natural density one,
\[
 \tr(\Fr_v^{-1}\mid U)\in\Z,\qquad
 \bigl|\tr(\Fr_v^{-1}\mid U)\bigr|\le C_0q_v^\theta .
\]
Then $\det(T-\Fr_v^{-1}\mid U)\in\Z[T]$ for almost all $v$.

Applying A to $M^\vee$ after extending scalars gives the same statement
for geometric Frobenius on $M$, since $\Fr_v^{-1}$ on the dual acts by
the transpose of $\Fr_v$ on $M$. We use this version throughout.

\begin{proof}[Proof of Theorem~\ref{th:main}(1)]
It suffices to treat a single abelian variety $A$, since $p$-rank is
additive under products. Let $g=\dim A>0$, the case $g=0$ being immediate,
and put $H=H^1_{\et}(A_{\overline K},\Ql)$. At a good degree-one place
$v\nmid\ell$, write $\alpha_1,\ldots,\alpha_{2g}$ for the roots of the
Frobenius polynomial on $H$. View the roots in $\overline{\Q}_p$ and
normalize $v_p(p)=1$. The slopes $v_p(\alpha_j)$ lie in $[0,1]$ and
occur in pairs $\lambda,1-\lambda$. The number of slope-zero roots
is the $p$-rank $f_v$ of $A_v$ \cite[\S2]{J}, \cite{KM}.

Choose $s$ maximal such that $\{v\mid f_v=s\}$ has positive upper natural
density. Such an $s$ exists by finite subadditivity. The finitely many
strata with $f_v>s$ have union of density zero. Hence $f_v\le s$ on a
set of natural density one.

Suppose $s<g$ and put $M=\bigl(\extp{s+1}H\bigr)(1)$. Wherever $f_v\le s$,
each product of $s+1$ roots with distinct indices has positive valuation.
Their sum is a rational integer, hence divisible by $p$. Thus
\[
 \tr(\Fr_v\mid M)=p^{-1}e_{s+1}(\alpha_1,\ldots,\alpha_{2g})\in\Z,
 \qquad
 |\tr(\Fr_v\mid M)|\le \binom{2g}{s+1}p^{(s-1)/2},
\]
where $e_j$ is the $j$th elementary symmetric polynomial and the estimate
follows from the Weil bounds.

By A, at almost every degree-one place all these products divided by $p$
are algebraic integers. Choose such a place with $f_v=s$. There are $s$
slopes zero and $s$ slopes one. Since $2g-2s>0$, there is a slope
$0<\lambda<1$. The product of the $s$ unit roots and a root of slope
$\lambda$, divided by $p$, has valuation $\lambda-1<0$, a contradiction.
Thus $s=g$.
\end{proof}

\section{Comparing the archimedean factors}\label{sec:completion}

From now on representations are defined over a finite extension
$E\subset\Qb$ of $\Ql$, and we extend scalars when necessary. We call
$M$ \emph{pure of weight $d\in\Z$} if, outside a finite set of places,
the eigenvalues of $\Fr_v$ are algebraic and have absolute value $q_v^{d/2}$
under every complex embedding.

We assign index $a$ to the Hodge--Tate line $\Cl(-a)$. More precisely,
for an embedding $K\hookrightarrow\Qb$ choose a corresponding decomposition
group. Restrict locally to an open subgroup fixing $E$ and consider
$\Cl\otimes_E M$ with the diagonal semilinear action. We call $M$
\emph{Hodge--Tate} if at each embedding, after such a restriction, this
space is a sum of lines $\Cl(-a)$. The multiplicities are unique and
unchanged by further finite extension \cite[Theorem~2.2.7 and
\S\S2.3--2.4]{BC}. Twisting by $j$ subtracts $j$ from each index.

\subsection*{The two analytic hypotheses}
Let $L$ be a totally imaginary number field and $R$ an absolutely
semisimple representation of $G_L$ of rank $r>0$, pure of positive even
weight $w$. Suppose
\[
 \det(T-\Fr_v\mid R)\in\Z[T]\qquad\text{for almost all }v .
\]
Fix a field isomorphism $\iota:\Qb\xrightarrow{\sim}\C$. Using $\iota$
on coefficients and writing $I_v$ for inertia, put
\[
 L^{(\ell)}(R,t)=\prod_{v\nmid\ell}
       \det(1-q_v^{-t}\Fr_v\mid R^{I_v})^{-1},
 \qquad z=t-\frac{w}{2}.
\]
This product includes the factors at ramified places away from $\ell$.
By purity it converges absolutely sufficiently far to the right.

A \emph{completion with gamma factor $G$} is an entire function $\Xi$,
nonvanishing for $\Re z<0$, such that
\begin{equation}\label{eq:completion}
 \Xi(t)=P(t)\,G(t)\,D(\ell^{-t})^{-1}\,L^{(\ell)}(R,t)
        \qquad(\Re t\gg 0).
\end{equation}
Here $P(t)=[z(z-1)]^m e^{bt+c}$ for $m\in\Z_{\ge0}$ and $b,c\in\C$,
and $D\in\C[X]$ with $D(0)=1$. The two completions use the same $\iota$
and the same partial Euler product, but $P$ and $D$ may differ. We use
\[
 \GR(u)=\pi^{-u/2}\Gamma(u/2),\qquad
 \GC(u)=2(2\pi)^{-u}\Gamma(u).
\]

\subsection*{B. Completion from integrality}
There is a completion with
\[
 G_B(t)=\prod_{j=1}^{r[L:\Q]}\GR\left(t+\frac{k_j-w}{2}\right),
 \qquad k_j\in\{0,\ldots,w+2\},\qquad k_j\equiv w\pmod 2 .
\]

\subsection*{C. Completion from Hodge--Tate indices}
Suppose $R$ is Hodge--Tate. For $\tau:L\hookrightarrow\C$, let
$a_{\tau,1},\ldots,a_{\tau,r}$ be the indices at $\iota^{-1}\tau$.
The indices at $\iota^{-1}\bar\tau$ form the multiset $\{w-a_{\tau,j}\}_j$,
and there is a completion with
\[
 G_C(t)=\prod_{\tau\ {\rm mod\ conj.}}\prod_{j=1}^r
         \GC(t-b_{\tau,j}),\qquad
 b_{\tau,j}=\min\{a_{\tau,j},w-a_{\tau,j}\},
\]
where we take one embedding from each complex conjugate pair.

\begin{lemma}\label{lem:effective}
Assume B and C. If $R$ is Hodge--Tate, then all its indices lie in $[0,w]$.
\end{lemma}
\begin{proof}
Put $g_B=1/G_B$ and $g_C=1/G_C$. These functions are entire.
Eliminating the common Euler product from \eqref{eq:completion} gives
\begin{equation}\label{eq:entire}
 \Xi_B(t)g_B(t)D_B(\ell^{-t})P_C(t)
   =\Xi_C(t)g_C(t)D_C(\ell^{-t})P_B(t).
\end{equation}
This holds first in a right half-plane and hence everywhere.

We claim that $g_B$ and $g_C$ have the same order at each of $0$ and $-1$.
Fix $t_0$ equal to either point. To account for possible zeros of the
two $D$-terms at $t_0$, first take orders at
\[
 t_1=t_0+\frac{2\pi i}{\log\ell}.
\]
Both $g_B$ and $g_C$ are nonzero at $t_1$, since all their zeros are real.
The functions $\Xi_B,\Xi_C,P_B,P_C$ are nonzero at both points since
$\Re(t_i-w/2)<0$. Thus \eqref{eq:entire} gives equality of the orders
of the two $D$-terms at $t_1$. By periodicity they also have equal orders
at $t_0$. Taking orders in \eqref{eq:entire} at $t_0$ proves the claim.

Now add the two orders. Each shift $u=(k_j-w)/2$ is an integer at most
one, so exactly one of $u$ and $u-1$ is a nonpositive even integer.
These integers are precisely the simple zeros of $1/\GR$. Hence
\[
 \ord_0g_C+\ord_{-1}g_C=\ord_0g_B+\ord_{-1}g_B=r[L:\Q].
\]
The zeros of $1/\GC(t-b)$ are $b,b-1,\ldots$, all simple. Its contribution
to the sum is two for $b\ge0$, one for $b=-1$ and zero for $b\le-2$.
There are just $r[L:\Q]/2$ complex factors. Each must therefore contribute
two. Thus $b_{\tau,j}\ge0$ for all $\tau,j$, and conjugate symmetry gives
the assertion at both embeddings of each pair.
\end{proof}

The upper bound in B is essential to this count. For example,
$\GC(t+1)=\GR(t+1)\GR(t+2)$ would require $k=w+4$ for the second factor.
The proof uses nonvanishing of the completions only at the two real points
and their indicated translates.

\section{A criterion for nondivisibility}\label{sec:trace}

\begin{proposition}\label{prop:effectivity}
Assume A, B and C. Let $M\ne0$ be a Hodge--Tate representation of $G_K$
pure of integral weight $d$. If $\tr(\Fr_v\mid M)\in\Z$ on a set of
natural density one, then $d\ge0$ and every Hodge--Tate index of $M$
belongs to $[0,d]$.
\end{proposition}
\begin{proof}
Purity bounds the absolute value of each integral trace outside a finite
set by $(\dim M)q_v^{d/2}$. Applying A to $M^\vee$ gives
$\det(T-\Fr_v\mid M)\in\Z[T]$ for almost all $v$. If $d<0$, the constant
term would be a nonzero integer of absolute value $q_v^{d\dim M/2}<1$.

To arrange a totally imaginary field and positive even weight, put
\[
 L=K(\sqrt{-1}),\quad
 N=\bigl((M|_{G_L})^{\otimes 2}\bigr)(-1),\quad
 R=(N\otimes_E\Qb)^{\ssm},\quad w=2d+2 .
\]
The tensor square is over $E$. Let $u\nmid\ell$ be a place of $L$ above
an unramified place $v$ where the Frobenius polynomial of $M$ is integral
and pure. Write $f$ for the relative residue degree. If $\alpha_j$ are
the roots at $v$, the roots for $R$ at $u$ are $q_u\alpha_j^f\alpha_k^f$
for all ordered pairs $(j,k)$. Their elementary symmetric functions are
symmetric polynomials over $\Z$ in the $\alpha_j$. Thus $R$ has integral
Frobenius polynomials at almost all places and is pure of weight $w$.

Let $a$ be an index of $M$ and extend the corresponding embedding to $L$.
Restriction preserves the index. The tensor square and twist give an index
$2a+1$ of $N$. To pass to $R$, choose a finite extension of $E$ over
which a composition series is defined. Restrict locally to an open subgroup
fixing this extension and extend scalars to $\Cl$. All subquotients are
Hodge--Tate and the multiplicities of their indices are additive
\cite[Proposition~2.4.4]{BC}. Hence $R$ has the same indices as $N$.

Lemma~\ref{lem:effective} gives $0\le2a+1\le2d+2$. Since $a$ is integral,
$0\le a\le d$.
\end{proof}

\begin{corollary}\label{cor:nondiv}
Assume A, B and C. Let $V$ be Hodge--Tate and pure of integral weight,
with index zero at some embedding. Suppose $a_v=\tr(\Fr_v\mid V)$ is
a rational integer at almost all degree-one places. Then the degree-one
places with $a_v\in\Z\setminus p\Z$ have positive upper natural density.
\end{corollary}
\begin{proof}
Otherwise the indicated set has density zero. Since degree-one places
have density one, $\tr(\Fr_v\mid V(1))=a_v/p$ is integral on a set of
density one. But $V(1)$ has index $-1$, contrary to
Proposition~\ref{prop:effectivity}.
\end{proof}

\section{One trace for all Hodge polygons}\label{sec:polygon}

\begin{proposition}\label{prop:vertices}
Let $X_1,\ldots,X_m$ be smooth projective varieties over $K$.
There is a pure Hodge--Tate representation $V$ of $G_K$ over $\Ql$ of
integral weight, with smallest index zero of multiplicity one at every
embedding, such that for almost all finite places $v$,
\[
 a_v=\tr(\Fr_v\mid V)\in\Z,\qquad
 p\nmid a_v\quad\Longleftrightarrow\quad
      X_{j,v}\text{ is ordinary for every }j.
\]
This assertion is independent of A, B and C.
\end{proposition}

\begin{proof}
Fix one of the varieties $X/K$. After removing finitely many places, we
have a smooth projective model whose Hodge and de Rham cohomology modules
are locally free and commute with base change. This follows from generic
freeness and cohomology and base change. In particular the Hodge numbers
of $X_v$ agree with those of $X$. We also omit places over $\ell$ and
those ramified over $\Q$, so $\OO_{K_v}=W(k_v)$.

\smallskip
\noindent\textit{The representation attached to a vertex.}
Fix a cohomological degree $i$. Write
\[
 V_i=H^i_{\et}(X_{\overline K},\Ql),\qquad
 b_i=\dim V_i,\qquad a_1\le\cdots\le a_{b_i}
\]
for the representation, its dimension and its Hodge--Tate indices.
By Hodge--Tate comparison \cite[Theorem~2.2.3]{BC}, an index $a$ occurs
with multiplicity $\dim_K H^{i-a}(X,\Omega^a_{X/K})$. The list is
independent of the embedding and, by Hodge symmetry, symmetric about
$i/2$. Let $H_i$ be the Hodge polygon, with ordinates
\[
 H_i(k)=\sum_{j=1}^k a_j,\qquad 0\le k\le b_i.
\]
For each interior vertex, that is, each $1\le k<b_i$ with $a_k<a_{k+1}$,
put
\begin{equation}\label{eq:vertex}
 W_{i,k}=\bigl(\textstyle\extp{k}V_i\bigr)\bigl(H_i(k)\bigr).
\end{equation}
The gap at $k$ makes $\{1,\ldots,k\}$ the unique set of $k$ positions
whose indices sum to $H_i(k)$. Hence $W_{i,k}$ has smallest index zero with multiplicity one. By
the Weil conjectures \cite{D}, it is pure of weight $ik-2H_i(k)>0$.
Indeed, the average of the first $k$ indices is strictly less than the
average $i/2$ of the entire list.

\smallskip
\noindent\textit{The trace at a vertex.}
Write $q_v=p^f$ and order the Frobenius roots $\alpha_1,\ldots,\alpha_{b_i}$
on $V_i$ so that $\lambda_j=v_p(\alpha_j)/f$ are nondecreasing.
By smooth proper base change and Katz--Messing \cite{KM}, the characteristic
polynomial is that of the $q_v$-power Frobenius $\Phi^f$ on
$H^i_{\cris}(X_v/W(k_v))[1/p]$, where $\Phi$ denotes crystalline Frobenius.
For an orbit of $d$ geometric components, apply the comparison to one
component $Y$ over $\F_{q_v^d}$. Since Frobenius permutes the summands
cyclically, the contribution of the orbit to $\det(1-T\Fr_v)$ is
$\det(1-T^d\Fr_v^d\mid H^i(Y))$ in either cohomology theory.
Thus the $\lambda_j$ are the Newton slopes. The Newton--Hodge inequality
for the smooth proper lift \cite[Theorem~1]{Y} gives
\[
 N_{i,v}(k)=\sum_{j=1}^k\lambda_j\ \ge\ H_i(k),\qquad 0\le k\le b_i,
\]
with equality at the endpoints. For each interior vertex let
\[
 c_{i,k,v}=\tr(\Fr_v\mid W_{i,k})
          =q_v^{-H_i(k)}e_k(\alpha_1,\ldots,\alpha_{b_i}).
\]
Then $c_{i,k,v}$ is a rational integer and
\begin{equation}\label{eq:unit}
 p\nmid c_{i,k,v}\quad\Longleftrightarrow\quad N_{i,v}(k)=H_i(k).
\end{equation}
Indeed, $e_k(\alpha_1,\ldots,\alpha_{b_i})\in\Z$ and its summands have
$p$-adic valuation at least $fN_{i,v}(k)$. The sole possible denominator
of $c_{i,k,v}$ is a power of $p$, and its valuation is at least
$f(N_{i,v}(k)-H_i(k))\ge0$. This proves integrality. Strict inequality
forces $p\mid c_{i,k,v}$, even if the excess is fractional.

Conversely, if $N_{i,v}(k)=H_i(k)$, comparison at $k-1$ and $k+1$ gives
\[
 \lambda_k\le a_k<a_{k+1}\le\lambda_{k+1}.
\]
Thus $\alpha_1\cdots\alpha_k$ is the unique summand of least valuation
in $e_k$. Its valuation is $fH_i(k)$, which proves \eqref{eq:unit}.

\smallskip
\noindent\textit{Simultaneous ordinarity.}
Take the tensor product in \eqref{eq:vertex} over all varieties, all
degrees and all interior vertices,
\[
 V=\bigotimes_{j,i,k}W_{i,k}(X_j),\qquad
 \tr(\Fr_v\mid V)=\prod_{j,i,k}c_{i,k,v}(X_j).
\]
An empty tensor product means $\Ql$. The trace is a $p$-adic unit exactly
when all Newton polygons pass through the corresponding Hodge vertices.
Between consecutive vertices convexity puts the Newton polygon below the
chord joining its endpoints, and the Hodge polygon is that chord. The
reverse inequality holds everywhere. This proves equality also in degrees
with no interior vertex.

By Bloch--Kato \cite[Proposition~7.3, condition~(6)]{BK}, equality in
every degree for the Hodge numbers of the special fiber is equivalent
to ordinarity together with torsion-freeness of crystalline cohomology in
every degree. Here crystalline--de Rham comparison for the smooth proper
lift \cite[7.26.3]{BO} identifies $H^i_{\cris}(X_v/W(k_v))$ with the free
de Rham cohomology module of the lift. Thus ordinarity implies equality
as well, proving both directions of the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}(2)]
Apply Corollary~\ref{cor:nondiv} to the representation of
Proposition~\ref{prop:vertices}. The restriction to degree one ensures
that the twist by $1$ divides the trace by $p$. Using one tensor product
avoids any assertion about intersections of sets of positive upper density.
\end{proof}

\section{Weak ordinarity and the Frobenius trace}\label{sec:weak}

\begin{corollary}\label{cor:trace}
Assume A, B and C. For a smooth projective $n$-fold $X/K$ there is a set
of degree-one places of positive upper natural density at which the trace
map
\[
 H^0(X_v,F^e_*\omega_{X_v})\longrightarrow H^0(X_v,\omega_{X_v})
\]
is surjective for every $e\ge1$. Here $F$ denotes absolute Frobenius on
$X_v$. In particular this holds for Calabi--Yau varieties in every dimension.
\end{corollary}
\begin{proof}
At any ordinary place given by Theorem~\ref{th:main}, the sequence
\[
 0\longrightarrow\OO_{X_v}\xrightarrow{\,F\,}F_*\OO_{X_v}
 \xrightarrow{\,d\,} B^1_{X_v}\longrightarrow0
\]
and the vanishing of all cohomology of $B^1_{X_v}$ show that Frobenius
acts bijectively on every $H^j(X_v,\OO_{X_v})$. By duality for the
finite morphism $F^e$, the map in the statement is dual to the $e$-fold
iterate in degree $n$.
\end{proof}

\subsection*{A direct proof for the top coherent cohomology}
For Corollary~\ref{cor:trace} alone, one exterior power suffices.
Suppose $h=\dim_K H^n(X,\OO_X)>0$, the other case being immediate after
shrinking the base. The smallest index of $\extp{h}V_n$ is zero and
has multiplicity one. At almost all degree-one places,
\begin{equation}\label{eq:det}
 \tr\bigl(\Fr_v\mid\textstyle\extp{h}V_n\bigr)
 \equiv \det\bigl(F\mid H^n(X_v,\OO_{X_v})\bigr)\pmod p .
\end{equation}
Here $F$ on the right is $\F_p$-linear because $k_v=\F_p$.

Indeed, by crystalline base change, the torsion-freeness in degrees
$n$ and $n+1$ identifies the reduction of $H^n_{\cris}(X_v/\Z_p)$ with
$H^n_{\dR}(X_v/\F_p)$ compatibly with Frobenius. Thus the characteristic
polynomial on $V_n$ reduces to that of de Rham Frobenius \cite[7.26.2]{BO}, \cite{KM}.
On the de Rham complex, viewed as a complex of sheaves of $\F_p$-vector
spaces, Frobenius factors as
\[
 \Omega^\bullet_{X_v/\F_p}\xrightarrow{\ \mathrm{pr}\ }\OO_{X_v}[0]
 \xrightarrow{\ f\mapsto f^p\ }\Omega^\bullet_{X_v/\F_p}.
\]
The second map is a map of complexes since $d(f^p)=0$. Let $\pi,u$ be
the maps induced in degree $n$. Then $u\pi$ is de Rham Frobenius and
$\pi u$ is coherent Frobenius. Comparing coefficients of $T^h$ in
Sylvester's identity $\det(1+Tu\pi)=\det(1+T\pi u)$ proves
\eqref{eq:det}. Apply Corollary~\ref{cor:nondiv} to $\extp{h}V_n$ and
use duality as above.

For example, let $X$ be a Calabi--Yau fourfold with $h=1$. If the
determinant in \eqref{eq:det} vanished on a set of density one, A would
give integral Frobenius polynomials almost everywhere for $V_4(1)$.
Its weight is already positive and even, so we may apply
Lemma~\ref{lem:effective} directly to its semisimplification over
$K(\sqrt{-1})$, omitting the tensor square of
Proposition~\ref{prop:effectivity}. Its index $-1$ gives a factor
$1/\GC(t+1)$ in $g_C$. This contributes one zero at $-1$ and none at
$0$, whereas the lemma requires two in total from every complex factor.

\begin{corollary}\label{cor:spread}
Assume A, B and C. Let a finite collection of smooth projective varieties
over a field of characteristic zero be given with models over a finitely
generated $\Z$-subalgebra $A$ of that field. There is a Zariski dense set
of closed points of $\operatorname{Spec} A$ with prime residue field at
which every fiber in the collection is smooth and ordinary.
\end{corollary}
\begin{proof}
Shrink the base so that the models are smooth and projective. For any
nonempty open $U$ in the resulting base, choose a closed point of
$U_{\Q}$ with residue field a number field $K$. Clearing denominators
extends the point to a morphism $\operatorname{Spec}\OO_K[1/N]\to U$
for some $N>0$. Theorem~\ref{th:main} gives a degree-one place away from
$N$ where all the specializations are ordinary. Its image in $U$ has
residue field contained in $\F_p$, hence equal to $\F_p$. It is a closed
point with the same fibers, as required.
\end{proof}

Taking top coherent cohomology as in Corollary~\ref{cor:trace} gives
the weak ordinarity conjecture of Musta\c{t}\u{a} and Srinivas
\cite[Conjecture~1.1]{MS} under A, B and C. Compare the specialization
argument in \cite[Proposition~5.3]{MS}.

\section{Applications to singularities and Calabi--Yau varieties}\label{sec:applications}

Throughout this section we assume A, B and C. Let $k$ be a field of
characteristic zero. We spread out the data over a finitely generated
$\Z$-subalgebra $R\subset k$ and write $s$ for a closed point of
$\operatorname{Spec}R$. We say that $X$ is of \emph{dense $\mathcal P$-type}
if $X_s$ has property $\mathcal P$ for a Zariski dense set of $s$.
For a marked $k$-point $x$ we spread out the section as well.

The implications from weak ordinarity in the next three corollaries
are due to Takagi and to Bhatt, Schwede and Takagi. We keep track of
the auxiliary varieties in their proofs to obtain the following
refinement. For any finite collection of varieties, pairs and ideals
satisfying the respective hypotheses, the reduction statements hold
on a \emph{single} dense set of $s$ with residue field $\F_p$. If the
data, including any marked points, are defined over a number field
$K$, we may take a set of degree-one places of $K$ of positive upper
natural density.

\subsection*{Choosing the reductions}
It suffices to show that, after shrinking the base, the desired
conclusions follow from ordinarity of finitely many smooth projective
varieties. Indeed, we then apply Corollary~\ref{cor:spread} to the union
of the lists. We may enlarge $R$ inside $\bar k$ to define the
auxiliary data, since the
image of a dense set is dense under the resulting dominant morphism
and a point with residue field $\F_p$ maps to one with the same field.
Over a number field we choose the auxiliary data over $\overline K$,
hence over a finite extension $L/K$, and use Theorem~\ref{th:main}
over $L$. A degree-one place of $L$ lies over a place of $K$ of the
same norm and with the same residue field. At most $[L:K]$ places
lie over any one place. The prime ideal theorem for both fields
therefore gives the asserted positivity over $K$.

The key step is to pass from the trace on global forms to the trace
on higher direct images. We recall the argument of Musta\c{t}\u{a}
and Srinivas \cite[Theorem~5.10 and Remark~5.11]{MS} for the direct
image, extended to higher direct images by Bhatt, Schwede and Takagi
\cite[Theorem~4.4]{BST}.

\begin{lemma}\label{lem:relative}
Let $\pi:Y\to T$ be a projective morphism of varieties over $k$, with
$Y$ smooth, and let $E$ be a reduced simple normal crossings divisor
on $Y$. After spreading out and shrinking the base, there is a finite
list of smooth projective varieties such that at every closed point $s$
where all of them have ordinary reduction, the trace maps
\begin{equation}\label{eq:relative}
 F_*^e R^i\pi_{s*}\bigl(\omega_{Y_s}(E_s)\bigr)
 \longrightarrow R^i\pi_{s*}\bigl(\omega_{Y_s}(E_s)\bigr)
\end{equation}
are surjective for all $i\ge0$ and $e\ge1$.
\end{lemma}
\begin{proof}
Work over a finite affine cover of $T$. Compactifying the morphism
and resolving the boundary without changing the given smooth pair
over each chart, we may assume that $Y$ and $T$ are projective.
Choose a very ample line bundle $L$ on $T$ such that every
$R^i\pi_*(\omega_Y(E))\otimes L$ is globally generated and has no
higher cohomology. For general $D\in|L|$, Bertini's theorem gives a
reduced simple normal crossings divisor $B=E+\pi^*D$. Spread out
these choices, shrinking the base so the same properties hold on
the fibers by generic freeness and cohomology and base change.

Take $Y$ and the connected components of each nonempty intersection
of components of $B$, including the individual components. Assume that
all varieties on this finite list have ordinary reduction at $s$.
Frobenius acts bijectively on the structure sheaf cohomology of these fibers
by the proof of Corollary~\ref{cor:trace}. The alternating resolution
of $\OO_{B_s}$ by the structure sheaves of the intersections gives
the same assertion for $B_s$. The ideal sequence of $B_s$ then
gives bijectivity on every $H^j(Y_s,\OO_{Y_s}(-B_s))$.

Suppress $s$. By Serre duality the trace
$F_*(\omega_Y(B))\to\omega_Y(B)$ is surjective on all cohomology
groups. It is dual to the $p$th power map
$\OO_Y(-B)\to F_*\OO_Y(-pB)\hookrightarrow F_*\OO_Y(-B)$.
Since $B\le E+p\pi^*D\le pB$, the trace factors through
\[
 F_*(\omega_Y(E+p\pi^*D))\simeq F_*(\omega_Y(E))\otimes\pi^*L
 \longrightarrow \omega_Y(E)\otimes\pi^*L .
\]
Hence the displayed arrow is surjective on cohomology. Its target
has Leray edge isomorphism
\[
 H^i(Y,\omega_Y(E)\otimes\pi^*L)
 \simeq H^0(T,R^i\pi_*(\omega_Y(E))\otimes L).
\]
Naturality of the edge map and the projection formula give surjectivity
on global sections of \eqref{eq:relative} tensored with $L$ for $e=1$.
The target is globally generated, so the sheaf map is surjective.
Iteration gives the result since $F_*$ is exact.
\end{proof}

\subsection*{Log canonical singularities and dense \texorpdfstring{$F$}{F}-pure type}
Let $X$ be a normal variety and $\Delta$ an effective $\Q$-divisor with
$K_X+\Delta$ $\Q$-Cartier. For nonzero coherent ideals $\mathfrak a_i$
and $t_i\in\Q_{\ge0}$, write $\mathfrak b=\prod_i\mathfrak a_i^{t_i}$.
Sharp $F$-purity of $(X_s,\Delta_s,\mathfrak b_s)$ at $x_s$ means that
for some $q=p^e$ with $e\ge1$ the map
\[
 \OO_{X_s,x_s}\longrightarrow
 \bigl(F_*^e\OO_{X_s}(\lceil(q-1)\Delta_s\rceil)\bigr)_{x_s},
 \qquad 1\longmapsto F_*^e c
\]
splits over $\OO_{X_s,x_s}$ for some
$c\in\prod_i\mathfrak a_{i,s,x_s}^{\lceil(q-1)t_i\rceil}$.
When $\Delta=0$ and there are no ideals, this is $F$-purity since
Frobenius is finite.

\begin{corollary}\label{cor:lc}
Over an algebraically closed field $k$, the triple $(X,\Delta,\mathfrak b)$
is log canonical at $x$ if and only if it is of dense sharply $F$-pure
type there. In particular, a normal $\Q$-Gorenstein variety is log
canonical if and only if it is of dense $F$-pure type.

If $(X,\Delta)$ is log canonical at $x$ and $\mathfrak a$ is a nonzero
ideal vanishing at $x$, the log canonical and $F$-pure thresholds satisfy
\[
 \operatorname{lct}_x(X,\Delta,\mathfrak a)=
 \operatorname{fpt}_{x_s}(X_s,\Delta_s,\mathfrak a_s)
 \qquad\text{on the chosen dense set.}
\]
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:spread}, Takagi's weak ordinarity hypothesis
holds. Thus \cite[Theorem~2.11]{Tak} gives both parts of
\cite[Conjecture~2.4]{Tak}. For the choice of places, the reduction in
\cite[Lemma~2.7]{Tak} replaces the ideals by finitely many general
members on a neighborhood of $x$. After a finite cover, the only
ordinarity input in the proof of \cite[Theorem~2.11]{Tak} is
\eqref{eq:relative} for $i=0$ on a log resolution, with the reduced
exceptional divisor and the strict transform of the positive boundary.
Lemma~\ref{lem:relative}
applies. The implication from dense sharply $F$-pure type to log
canonicity is unconditional \cite[Remark~2.5]{Tak}.

For the assertion about a $\Q$-Gorenstein variety, cover $X$ by
finitely many affine opens on which a multiple of $K_X$ is principal.
On each open the argument just cited gives surjectivity of the trace
as a sheaf map on the index-one cover, hence $F$-purity everywhere
on its reduction. This descends to the open by the normalized trace
of the cover, after excluding primes dividing its degree. Use all
these opens at once. The converse can be checked at each closed point.

For the threshold one takes the
rational exponent $t=\operatorname{lct}_x(X,\Delta,\mathfrak a)$.
Sharp $F$-purity at $t$ gives the lower bound, and the upper bound
comes from the fixed log resolution after shrinking the base.
\end{proof}

\subsection*{Multiplier ideals and test ideals}
Keep the assumptions on $X$ and $\Delta$, now over any $k$ of
characteristic zero. Write $\mathcal J$ for the multiplier ideal
and $\tau$ for the big test ideal.

\begin{corollary}\label{cor:ideals}
For every nonzero coherent ideal $\mathfrak a$ on $X$ there is a
dense set $S$ such that
\[
 \mathcal J(X,\Delta,\mathfrak a^t)_s
   =\tau(X_s,\Delta_s,\mathfrak a_s^t)
 \qquad\text{for every }s\in S\text{ and every real }t\ge0 .
\]
Here the subscript on the left denotes reduction of the multiplier
ideal computed in characteristic zero.
\end{corollary}
\begin{proof}
For $X$ smooth and $\Delta=0$ this is the implication of
\cite[Theorem~1.3]{MS}. In general apply Corollary~\ref{cor:spread}
and \cite[Theorem~5.3]{BST}. To see the uniformity, the proof in
\cite{BST} reduces on a finite affine cover to principal ideals and,
by a finite cover, to multiplier and test modules. Skoda's theorem
then reduces the comparison to a bounded interval. For each of the
finitely many intervals between successive jumping numbers in $[0,1]$,
\cite[Claim~5.4]{BST} gives a finite list of smooth projective varieties
for which bijectivity on top coherent cohomology suffices. Taking all these lists
at once proves the assertion.
\end{proof}

\subsection*{Du Bois singularities}
A scheme in characteristic $p$ is $F$-injective if for every local
ring $(A,\mathfrak m)$ on it Frobenius acts injectively on
$H^i_{\mathfrak m}(A)$ for all $i$.

\begin{corollary}\label{cor:db}
A reduced scheme $Z$ of finite type over $k$ has Du Bois singularities
if and only if it is of dense $F$-injective type.
\end{corollary}
\begin{proof}
This follows from \cite[Theorem~4.2]{BST} and Corollary~\ref{cor:spread}.
We recall how the choice of reductions enters the forward implication.
On each of finitely many affine charts embed $Z$ in a smooth variety
$T$ of larger dimension. Take a log resolution $\pi:Y\to T$ of the
ideal of $Z$, isomorphic off $Z$, and put $E=(\pi^{-1}Z)_{\mathrm{red}}$. The Du Bois condition gives a
quasi-isomorphism $\OO_Z\simeq R\pi_*\OO_E$. Spread out this
quasi-isomorphism and the equalities $R^j\pi_*\omega_Y=0$ for $j>0$
given by Grauert--Riemenschneider vanishing. By compatibility of trace with the residue
sequence and Lemma~\ref{lem:relative} the trace on $R^i\pi_{s*}\omega_{E_s}$
is surjective for every $i$. By duality these are the trace maps on
the cohomology sheaves of the dualizing complex of $Z_s$, up to a
shift. Local duality gives $F$-injectivity. The converse is Schwede's
unconditional theorem \cite[Theorem~6.1]{Sch}.
\end{proof}

\subsection*{Calabi--Yau varieties}
In the smooth case a volume form gives the splitting explicitly.

\begin{corollary}\label{cor:cy}
Let $X$ be a smooth geometrically integral projective $n$-fold
over a number field $K$,
$n>0$, with $\omega_X\simeq\OO_X$. At a set of degree-one places of
positive upper natural density, $X_v$ is ordinary and globally
Frobenius split, and the Frobenius polynomial in degree $n$ has
exactly one $p$-adic unit root, counted with multiplicity. No volume
form on $X_v$ is exact over its function field.

If also $H^i(X,\OO_X)=0$ for $0<i<n$, the degree-$n$ Artin--Mazur
formal group of the geometric special fiber has height one at the
same places.
\end{corollary}
\begin{proof}
Spread out a generator $\eta$ of $\omega_X$ and take ordinary
reductions as in Theorem~\ref{th:main}. The slope-zero segment of
the Hodge polygon in degree $n$ has length $h^{0,n}=1$, hence so
does that of the Newton polygon. By Corollary~\ref{cor:trace},
$\tr_{F^e}(F_*^e\eta_v)=c_e\eta_v$ with $c_e\in\F_p^\times$.
An $\OO_{X_v}$-linear retraction of the $e$-fold Frobenius is
\[
 F_*^e f\longmapsto
 \frac{\tr_{F^e}(F_*^e(f\eta_v))}{c_e\eta_v}.
\]
For $e=1$ the trace on top forms is the Cartier operator. It kills
exact forms at the generic point, whereas $c_1\eta_v\ne0$.
Finally, suppose that $H^i(X,\OO_X)=0$ for $0<i<n$.
These vanishings persist after shrinking. By
\cite[Theorem~2.1]{GK}, the height is the least $m\ge1$ for which
Frobenius is nonzero on $H^n(X_{\bar v},W_m\OO_{X_{\bar v}})$.
Already $m=1$ works by Corollary~\ref{cor:trace}.
\end{proof}

\begin{corollary}\label{cor:logcy}
Let $(X,\Delta)$ be a projective log canonical pair over an
algebraically closed field of characteristic zero, with $\Delta$
an effective $\Q$-divisor and $K_X+\Delta\sim_{\Q}0$. Then
$(X,\Delta)$ is of dense globally sharply $F$-split type. Thus on
the chosen dense set, for some $e=e(s)\ge1$, the natural map
\[
 \OO_{X_s}\longrightarrow
 F_*^e\OO_{X_s}\bigl(\lceil(p^e-1)\Delta_s\rceil\bigr)
\]
splits globally. In particular, $X_s$ is Frobenius split.
\end{corollary}
\begin{proof}
The zero-dimensional case is immediate. Otherwise use the cone
construction of Schwede and Smith \cite[\S\S5, 7]{SS}.
Choose a sufficiently ample line bundle with section ring $B$ generated
in degree one. The cone pair $(\operatorname{Spec} B,\Delta_B)$ is log
canonical by \cite[Proposition~5.4(2)]{SS}, where $\Delta_B$ is the
closure of the pullback of $\Delta$ to the punctured cone. After
shrinking, formation of the section ring commutes with reduction by
relative Serre vanishing in large degree and base change in the
remaining finitely many degrees.

Apply Corollary~\ref{cor:lc} at the vertex. A splitting there gives,
after clearing denominators, a $B_s$-linear map from the twisted
Frobenius module to $B_s$ whose value on $F_*^e1$ has nonzero constant
term. Give the source its $p^{-e}\Z$-grading. The degree-zero component
of the map, divided by this constant, splits the map on the whole
cone. Now \cite[Proposition~5.3(2)]{SS} gives the global splitting
on $X_s$. Restricting along $\OO_{X_s}\to F_*\OO_{X_s}\to
F_*^e\OO_{X_s}(\lceil(p^e-1)\Delta_s\rceil)$ gives the last assertion.
\end{proof}

\appendix
\section{The arithmetic hypotheses and their proposed sources}\label{app:inputs}

We explain how A, B and C arise from the statements in
\href{https://math.mit.edu/~drew/gln/challenge/Challenge.lean}{\code{Challenge.lean}},
archived at commit \code{2e2c0bfdd88e} of \code{constantterm/gln}
\cite{GL,S}. This file specifies the targets. The proofs are supplied
separately in the repository. Sutherland's checks \cite{S} concern the
formal proofs against those targets. The passage to the classical
statements used here requires a separate interpretation, which we give
below. Our results use the classical formulations in
Sections~\ref{sec:intro} and~\ref{sec:completion} as hypotheses. For a wider account
of the formal statements see \cite[\S4.2 and Appendix~B.6]{Rau}.

\subsection*{The clauses used}
Four conjuncts of the theorem
\code{Results.purity\_and\_riemann\_hypothesis}
(line~37643 of the archived source) suffice. We omit the prefix
\code{MainClauses} where applicable.
\begin{enumerate}
\item \code{IntegralRep.Main} supplies A.
\item \code{FontaineMazurTheory.HasseWeilWithTrueFactors} supplies B.
\item The criterion in \code{ArithmeticGeometry.Purity.Result} supplies
the geometricity hypothesis needed for C.
\item \code{ArithmeticGeometry.FunctionalEquation} contains
\code{PureFunctionalEquation}, which gives the completion in C.
\end{enumerate}
The implications requiring a choice of local Langlands data are separate.
In particular the criterion in the third item belongs to the first,
unconditional conjunct of \code{Purity.Result}.

\subsection*{A. Frobenius and density}
\code{IntegralRep.norm} is the absolute norm of a prime ideal. The quotient in \code{DensityOne} uses integral cutoffs, which
suffice since norms are integers. For a prime $\mathfrak P$ above $v$,
the condition \code{IsFrobeniusOf} reads
\[
 \sigma x\equiv x^{q_v}\pmod{\mathfrak P}
       \qquad\text{for every integral }x.
\]
It implies $\sigma x\in\mathfrak P$ if and only if $x\in\mathfrak P$.
Thus $\sigma$ stabilizes $\mathfrak P$ and induces arithmetic Frobenius.
Lifts exist by \code{Basics.frobenius}. At an unramified place all the
lifts at all primes above $v$ give the same trace and characteristic
polynomial.

For a representation as in A, \code{Rep.IsIntegral} means that
\code{HasExponent} holds for some real exponent. The set in that
definition contains the density-one set in A. Choose a composition
series by \code{Basics.series} and apply \code{Theorems.purity}.
The field \code{IsPure.integral} gives an integral characteristic
polynomial for the original representation at every \code{IsGood} place.
The complement is finite by \code{Basics.good}.

\subsection*{B. The change of variable}
In \code{HasseWeilWithTrueFactors} take $F=L$ and use $\Q$ as the
coefficient number field for the polynomials. Outside a finite set
containing the ramified places and the places above $\ell$, use the
integral pure Frobenius polynomials of Section~\ref{sec:completion},
enlarging the set to include any exceptions. On the set itself use
arbitrary polynomials. The matrix in the hypothesis is $R(\sigma^{-1})$
for the arithmetic lift $\sigma$.

The variable of the asserted entire function $\xi$ is $z=t-w/2$.
Put $\Xi_B(t)=\xi(z)$. Its zeros have $\Re z=1/2$. There are $r[L:\Q]$ shifts, with
\[
 \GR(z+k/2)=\GR\bigl(t+(k-w)/2\bigr),\quad
 0\le k\le w+2,\qquad k\equiv w\pmod 2.
\]
The conductor term $N^{z/2}$ is exponential in $t$ since $N>0$.
The separate multiset of parameters $\beta$ contributes
\[
 \prod_\beta(1-\beta\ell^{-z})^{-1}=D_B(\ell^{-t})^{-1},
 \qquad D_B(X)=\prod_\beta(1-\beta\ell^{w/2}X).
\]
At $v\nmid\ell$ the exponent is $-w/2-z=-t$. The polynomial specified
by \code{HasCharpolyOn} is that of geometric Frobenius on the inertia
invariants. This gives \eqref{eq:completion} for B.

\subsection*{C. The geometricity hypothesis}
Let $\alpha_j$ denote the geometric Frobenius roots of $R$ at a place
$v\nmid\ell$ where purity and integrality hold. After applying $\iota$,
\[
 \{q_v^w/\alpha_j\}_j=\{\overline{\alpha_j}\}_j=\{\alpha_j\}_j
\]
as multisets. The first equality follows from purity, the second from
rationality of the characteristic polynomial. The left side lists the
arithmetic Frobenius roots of $R(w)$. Thus the arithmetic trace of
$R(w)$ is an integer of absolute value at most $rq_v^{w/2}$ at almost
all places.

In \code{ArithmeticGeometry.Purity.IsIntegralSummand} take $U=R$,
$m=w$, $V=R(w)$ and the auxiliary summand of rank zero. The identity
required for every $g\in G_L$ is
\[
 \tr(g\mid R(w))=\chi_\ell(g)^w\tr(g\mid R).
\]
Since $R$ is absolutely semisimple, every invariant subspace over $\Qb$
has an invariant complement. The last implication of \code{Purity.Criterion}
therefore gives \code{Model.Geometric} for $R$. This is precisely the
condition \code{ArithmeticGeometry.IsGeometric} used in the functional
equation. Both definitions require continuity, finite ramification and
the predicate \code{FontaineMazurTheory.IsDeRham}.

The first conjunct of the separate theorem
\code{Results.arithmetic\_\allowbreak representations\_de\_rham}
provides another route. Its assertion
\code{GlobalDeRham.\allowbreak ArithmeticRepresentationsAreDeRham}
gives the same predicate from the hypotheses verified for B and the
existence of invariant complements.

\subsection*{C. The finite factors}
Realize $L$ inside $\overline{\Q}$ and choose an $L$-isomorphism
$c:\overline{\Q}\xrightarrow{\sim}\overline L$. Transport $R$ to
$\operatorname{Gal}(\overline{\Q}/L)$ by
$\widetilde R(g)=R(cgc^{-1})$. The purity condition in
\code{PureFunctionalEquation} asks that the geometric roots have squared
absolute value $q_v^w$ at infinitely many places. This holds at almost
all places. Applying that assertion and taking the fields \code{factors}
and \code{lambda} of \code{IsFunctionalEquation} gives the local data
and an entire function $\Xi_C$. By \code{IsLambda} its zeros have
$\Re t=(w+1)/2$, and the product formula holds for $\Re t>w/2+1$.

At $v\nmid\ell$, \code{IsSerreFactors.away} uses the same
\code{HasCharpolyOn} condition as B. Transport by $c$ identifies the
inertia groups and the Frobenius actions on their fixed spaces, even at
ramified places. Thus the two partial Euler products agree at every place
away from $\ell$.

For $v\mid\ell$, \code{IsSerreFactors.finite} gives the inverse local
factor $\operatorname{detOn}(1-q_v^{-t}\Phi_v,W_v)$ via
\code{InverseLFactor}$_2$. Here $W_v$ denotes \code{invN}, and
\code{ptV} selects a prime above $v$, giving the norm $q_v$.
The function \code{detOn} returns zero if the endomorphism fails to
preserve $W_v$. Since $q_v^{-t}\ne0$, preservation is equivalent to
$\Phi_v W_v\subseteq W_v$, independently of $t$. Failure would make
the factor identically zero. With the formal convention $0^{-1}=0$,
every partial product containing $v$ would vanish. This contradicts
\code{IsLambda}, since $\Xi_C$ and the factors by which it is divided
are nonzero sufficiently far to the right.

Thus the inverse local factor is the usual determinant. Writing
$q_v=\ell^{f_v}$ gives
\[
 D_C(X)=\prod_{v\mid\ell}\det(1-X^{f_v}\Phi_v\mid W_v),
 \qquad D_C(0)=1.
\]
Lemma~\ref{lem:effective} allows $D_C$ to differ from $D_B$.

\subsection*{C. The archimedean factors}
For $\tau:L\hookrightarrow\C$, extend $\iota^{-1}\tau$ to
$e:\overline{\Q}\hookrightarrow\Qb$. The field
\code{IsSerreFactors.weights} refers to \code{HasWeights} in the
namespace \code{ReciprocityAllWeights.\allowbreak LocalGlobalCompatibility}.
It gives a
$\Cl$-basis $x_j$ such that for $g$ near $1$ in $G_{\Q_\ell}$,
\[
 \widetilde R(e^{-1}ge)\,g(x_j)=\chi_\ell(g)^{-a_j}x_j.
\]
Indeed $e(\overline{\Q})$ is the subfield of $\Qb$ algebraic over $\Q$,
so the element required to intertwine $e$ and $g$ is uniquely $e^{-1}ge$.
Restrict to an open subgroup fixing $e(L)$ and the finite coefficient
field. Tate--Sen identifies the multiset of the $a_j$ with the indices at
$\iota^{-1}\tau$ in our convention. In particular the cyclotomic line
has index $-1$.

The field \code{symm} gives the complementary indices at $\bar\tau$.
Since $L$ is totally imaginary, only complex factors occur in
\code{LocalFactors.gamma}, giving exactly $G_C$. The formula in
\code{IsLambda} thus yields \eqref{eq:completion} with
$P_C(t)=[z(z-1)]^m$. We use the product formulas only in a right
half-plane. Elsewhere we work with the entire reciprocals of the
classical gamma factors, so the value assigned at a pole in the formal
definitions \cite{Gamma} plays no role.

\subsection*{Use of AI}
OpenAI's ChatGPT helped develop the exterior-power and gamma-factor
arguments, draft the proofs and interpret the archived Lean statements.
OpenAI Codex (GPT-6) helped develop the applications, check the
arguments and references, revise the text and prepare the \LaTeX{} source. The deductions in this
paper have not been checked in Lean.

\begingroup
\linespread{0.92}\selectfont

\endgroup
\end{document}